\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,62,107}
\usepackage[colorlinks,allcolors=ink]{hyperref}
\hypersetup{pdfauthor={Luca Blanchi},pdftitle={Cap Products and Lower Bounds for Integral Simplicial Volume}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\F}{\mathbb F}
\newcommand{\CP}{\mathbb {CP}}
\newcommand{\HP}{\mathbb {HP}}
\newcommand{\RP}{\mathbb {RP}}
\newcommand{\vol}[2]{\lVert #1\rVert_{#2}}
\DeclareMathOperator{\rk}{rank}

\numberwithin{equation}{section}

\begin{document}
\title[Cap products and simplicial volume]{Cap Products and Lower Bounds for Integral Simplicial Volume}
\author{Luca Blanchi}
\date{December 21, 2026}
\thanks{Under my direction, AI systems developed the proofs and wrote and reviewed this paper. No human has reviewed the mathematics.}
\begin{abstract}
Let $M$ be a compact connected manifold oriented over a field $K$. We prove that the support of every relative fundamental cycle over $K$ has size at least the sum of the even Betti numbers of $M$ and at least the sum of the odd Betti numbers. In particular, the integral simplicial volume of $M$, when orientable, is at least $|\chi(M)|$. The proof estimates cap products in degrees of the same parity simultaneously. For compact connected oriented manifolds of finite CW pair type, the analogous bound for $L^2$-Betti numbers yields the same sharp Euler characteristic bound for integral foliated simplicial volume. We also show that the weightless mod~$2$ simplicial volume of complex projective $n$-space is $2^n$.
\end{abstract}
\maketitle

\section{Introduction}
A fundamental cycle with $N$ simplices in its support gives, by cap product, a presentation of each relative homology group as a subquotient of a vector space of dimension $N$. Taking the largest Betti number discards the relations between these presentations. For instance, for a product of $k$ two-spheres this gives the middle binomial coefficient, whereas we obtain $2^k$.

For a homology class over a field $K$, let $\vol\alpha{(K)}$ denote the least support size of a representative. For a manifold we apply the same notation to its relative fundamental class. We use ordinary singular chains throughout.
For a space $X$, a subspace $A$, a field $K$ and
$\alpha\in H_m(X,A;K)$, put
\[
 r_d(\alpha)=\rk_K\bigl(H^d(X;K)
          \xrightarrow{\;\frown\alpha\;} H_{m-d}(X,A;K)\bigr).
\]
We use the convention with the cochain evaluated on the front face.
The core observation is that evaluations in degrees of the same parity
can be used simultaneously. The constant cochain in every positive even
degree is exact. Inserting such a cochain in the gap between a front
face and a back face produces a zero cohomological pairing.

\begin{theorem}\label{intro-rank}
For every field $K$ and $\alpha\in H_m(X,A;K)$,
\[
 \vol\alpha{(K)}\ge
 \max_{\epsilon\in\{0,1\}}
       \sum_{\substack{0\le d\le m\\d\equiv\epsilon\ (2)}} r_d(\alpha).
\]
In particular, for a compact connected manifold $M$ oriented over $K$,
\[
 \vol{M,\partial M}{(K)}\ge
 B_K(M):=\max\left\{\sum_{d\text{ even}}b_d(M;K),
                     \sum_{d\text{ odd}}b_d(M;K)\right\}.
\]
\end{theorem}

For oriented manifolds the integral simplicial volume is at least $|\chi(M)|$ by reduction modulo two. This also holds after normalisation in any finite cover. The constant is attained by even-dimensional spheres, which are represented by two oppositely signed simplices. Individual Betti bounds give a dimension-dependent estimate \cite[Section~6]{LMR}. For integral foliated simplicial volume we obtain the same constant by filtering modules over a crossed product (Theorem~\ref{foliated}).

Adding the same constant coboundary to a cocycle can shorten a cap chain, as in the computation for real projective spaces in \cite{Blanchi}. We first prove the filtration estimate, then combine the two arguments for cup products. The final section treats measured coefficients.

\section{Graded cap evaluations}\label{sec-rank}

Let $(R,|\cdot|)$ be a commutative seminormed ring with $|1|=1$.
We use the unnormalised singular chain complex, including degenerate
simplices. If $c=\sum_\sigma a_\sigma\sigma$ is a reduced chain, put
$|c|_1=\sum_\sigma |a_\sigma|$. In a relative chain group omit the
simplices lying in the subspace. The infimum of $|c|_1$ over cycles
representing $\alpha$ is written $\vol\alpha R$. For the trivial
norm, which equals one on every nonzero element, use parentheses in
the subscript. A continuous map of pairs does not increase these
seminorms. See \cite{KL,LohFp} for the coefficient conventions.

Write $\sigma[i,\ldots,j]$ for the face on consecutive vertices.
For cochains $a_l$ of degrees $d_l$ and $D_l=d_1+\cdots+d_l$ with
$D_0=0$, the Alexander--Whitney formula evaluates their cup product on
a front face as
\[
 (a_1\smile\cdots\smile a_s)(\sigma[0,\ldots,D_s])
    =\prod_{l=1}^s a_l(\sigma[D_{l-1},\ldots,D_l]).
\]
We take absolute cohomology classes when capping with a relative
homology class.

For a pair $(X,A)$, a coefficient ring $R$ and
$\alpha\in H_m(X,A;R)$, let
\[
 I_d(\alpha)=\operatorname{im}\bigl(H^d(X;R)
                  \xrightarrow{\;\frown\alpha\;}H_{m-d}(X,A;R)\bigr).
\]
We first prove a statement about modules, so that the estimates
over fields, finite coefficient rings and von Neumann algebras
can be treated by the same argument.

\begin{lemma}\label{eval}
Let $c=\sum_{j=1}^N c_j\sigma_j$ be a relative cycle representing
$\alpha$. Fix a parity $\epsilon$. There are nested submodules
$W_e\subseteq\bigoplus_{j=1}^N c_j R$, indexed by degrees $e\equiv\epsilon\pmod 2$ between
zero and $m$, with surjections
\[
       W_e/W_{e-2}\longrightarrow I_e(\alpha).
\]
Here a missing initial module is zero. Consequently, if $\lambda$
is an additive nonnegative module length, with values in
$[0,\infty]$, then
\begin{equation}\label{length}
  \sum_{e\equiv\epsilon\ (2)}\lambda(I_e(\alpha))
                \le\sum_{j=1}^N\lambda(c_j R).
\end{equation}
\end{lemma}
\begin{proof}
For a cocycle $a$ of degree $d$ define its weighted evaluation
word
\[
     E_d(a)_j=c_j a(\sigma_j[0,\ldots,d]).
\]
Let $W_e$ be the sum of the images of $E_d$ for
$d\le e$ of the chosen parity. For $w\in W_e$ form the relative
chain $\sum_j w_j\sigma_j[e,\ldots,m]$. If $w=E_d(a)$ with
$d<e$, this chain is the cap of $c$ with
$a\smile 1_{e-d}$. This cochain is exact because $e-d$ is
positive and even. The corresponding cap chain therefore
represents zero. If $d=e$, the chain is $a\frown c$.
Thus every $w\in W_e$ gives a cycle whose class depends only
on the coset in $W_e/W_{e-2}$. Its image is precisely
$I_e(\alpha)$. Additivity of $\lambda$ and the inclusion of the
largest $W_e$ in the indicated direct sum give \eqref{length}.
\end{proof}
The filtration is necessary here: representatives from different
degrees need not admit a common choice of linear sections over
a ring.

\begin{proof}[Proof of Theorem~\ref{intro-rank}]
Take $R=K$ and $\lambda=\dim_K$. Every nonzero coefficient
contributes one to the right of \eqref{length}. The left side is
$\sum_{e\equiv\epsilon(2)}r_e(\alpha)$. The manifold assertion
follows by Poincar\'e--Lefschetz duality.
\end{proof}
Over a field, $r_e(\alpha)$ also equals the rank of the bilinear
pairing
\[
 H^e(X;K)\times H^{m-e}(X,A;K)\to K,\qquad
 (u,v)\mapsto\langle u\smile v,\alpha\rangle
\]
by the universal coefficient theorem. For a closed connected $K$-oriented $4k$-manifold with $k\ge1$,
degrees $0,2k,4k$ alone give $\vol M{(K)}\ge b_{2k}(M;K)+2$.
Over $\F_2$ a positive
even-dimensional absolute cycle has even support, by summing
its boundary coefficients. Thus the bound in that case can
also be rounded to an even integer.

\subsection{Coefficients of integral cycles}
L\"oh \cite[Question~1.4 and Proposition~2.11]{LohFp} compared support and integral norm when a single Betti number attains the support bound. The same reduction argument applies to a whole parity.

\begin{corollary}
Let $\sum_{j=1}^s a_j\sigma_j$ be an integral fundamental cycle of a compact connected oriented manifold $M$, written with distinct simplices and nonzero coefficients modulo the boundary subcomplex. For every prime $p$,
\[
 \#\{j:p\mid a_j\}\le s-B_{\F_p}(M).
\]
If $s=B_\Q(M)$, all $a_j$ are signs and
$\vol{M,\partial M}\Z=\vol{M,\partial M}{(\Z)}=s$.
\end{corollary}
\begin{proof}
Reduction modulo $p$ deletes exactly the indicated terms. Apply Theorem~\ref{intro-rank} to the remaining cycle. Since $B_{\F_p}(M)\ge B_\Q(M)$ by universal coefficients, equality $s=B_\Q(M)$ leaves no prime divisor of any coefficient.
\end{proof}

\subsection{Local coefficients}
Let $L$ be a local system of modules over a field $K$ or a finite
commutative ring $R$, with free fibres of rank $t$. Use the
same evaluation construction on each simplex, identifying the
fibres over its vertices by transport along the simplex.
In the back face at degree $e$ transport the evaluation word
to vertex $e$. The contribution of a lower degree $d$ still
equals capping with $a\smile 1_{e-d}$, now using the cup
product with local coefficients. Consequently the proof of
Lemma~\ref{eval} gives:
\begin{proposition}\label{local}
With the indicated coefficients and $t>0$,
\[
 \max_\epsilon\sum_{d\equiv\epsilon\ (2)}
   \lambda\bigl(\operatorname{im}(H^d(X;L)
                     \xrightarrow{\frown\alpha}H_{m-d}(X,A;L))\bigr)
     \le t\sum_j\lambda(c_jR).
\]
In particular, over a field this gives $t\vol\alpha{(K)}$
as an upper bound for the larger parity sum of the cap ranks.
For a compact manifold oriented over $K$, the ranks are
$\dim_K H^d(M;L)$ by duality.
\end{proposition}
Here the coefficient ring for the fundamental class is the
constant system. No triviality of the monodromy of $L$ is
required.

\section{Shortening cap chains}

\begin{proposition}\label{averaging}
Suppose each $u_l\in H^{d_l}(X;R)$ has a probability distribution of
cocycle representatives $a_l$ such that all evaluations are
measurable and $\mathbb E|a_l(\tau)|\le\lambda_l$ for every singular
$d_l$-simplex $\tau$. If $\sum d_l\le m$ and $\alpha\in H_m(X,A;R)$,
then
\[
  \vol{(u_1\smile\cdots\smile u_s)\frown\alpha}R
     \le\left(\prod_{l=1}^s\lambda_l\right)\vol\alpha R.
\]
\end{proposition}
\begin{proof}
Fix a cycle $c$ representing $\alpha$ and choose the representatives
independently. The cap chain always represents the same class. Its
norm is bounded by the sum over the terms of $c$ of their coefficient
norms multiplied by the product of the evaluations in absolute
value. Taking expectations gives the proposed bound with $|c|_1$ in
place of $\vol\alpha R$. Take the infimum.
\end{proof}

Denote by $1_d$ the cochain taking value one on every singular
$d$-simplex. If $d>0$ is even, $1_d=\delta 1_{d-1}$, by the alternating
sum in the coboundary formula. Hence every translate $a+t1_d$ of a
cocycle represents the same class. On a compact coefficient ring
take $t$ with normalised additive Haar distribution.
For a finite ring of cardinality $q$ and the trivial norm, the mean
of $|a(\tau)+t|$ is $(q-1)/q$. In $\Z_p$, with $|p|_p=p^{-1}$, it is
\[
 \sum_{j=0}^\infty(1-p^{-1})p^{-2j}=\frac p{p+1}.
\]

\begin{corollary}\label{cap}
Let $U$ be a product of $s$ classes of positive even degree.
For any homology class of sufficient degree,
\[
 \begin{array}{ll}
 \vol\alpha{(R)}\ge (q/(q-1))^s\vol{U\frown\alpha}{(R)}
 & (R\text{ finite},\ |R|=q>1),\\[1mm]
 \vol\alpha R\ge ((p+1)/p)^s\vol{U\frown\alpha}R
 & (R=\Z_p\text{ or }\Q_p).
 \end{array}
\]
In the $\Q_p$ case each factor of $U$ must come from $\Z_p$.
\end{corollary}
\begin{proof}
The finite and $\Z_p$ cases follow from Proposition~\ref{averaging}.
For $\Q_p$ take the same $\Z_p$-valued representatives after extension
of coefficients and apply the proposition to the $\Q_p$ chain.
\end{proof}
Over $\F_2$ with $s$ factors there is a stronger description at chain
level. Choose independently either $a_l$ or $a_l+1_{d_l}$. Each
simplex has a nonzero product of evaluations for precisely one of the
$2^s$ choices. This partitions the terms into cap chains representing
the same class before any cancellations.

\begin{proposition}\label{torsion}
Let $u_1,\ldots,u_s$ be torsion classes in $H^2(X;\Z)$ and let $U$ be
the product of their images in $H^*(X;R)$. Then
\[
   \vol\alpha R\ge2^s\vol{U\frown\alpha}R .
\]
\end{proposition}
\begin{proof}
Each $u_l$ is the image of a class in $H^1(X;\Q/\Z)$ under the
connecting homomorphism. Lift a representative to a rational
one-cochain $A_l$ with values in $[0,1)$. The cocycle
$b_l=\delta A_l$ is integral and takes values in $(-1,2)$ on
triangles, so its values are zero and one. The two cocycles
$b_l$ and $b_l-1_2$ represent the same integral class and, over
every $R$, have mean absolute evaluation $1/2$. Apply
Proposition~\ref{averaging}.
\end{proof}
One can mix these factors with those of Corollary~\ref{cap}, multiplying
the respective factors. For example, on a lens space $L_N^{2k+1}$
with $p\mid N$, the $k$th power of the mod-$p$ reduction of the
integral class from the circle bundle is nonzero. Its norm gives
$\vol{L_N^{2k+1}}{(\F_p)}\ge2^k$, as in \cite{Blanchi}. The same
method applies to products of distinct torsion classes.

\subsection{Combining the two estimates}

\begin{corollary}\label{mult}
For $U=u_1\smile\cdots\smile u_s$ as in
Corollary~\ref{cap} over $K=\F_q$, put
$\beta=U\frown\alpha$. Then
\[
 \vol\alpha{(\F_q)}\ge
  \left(\frac q{q-1}\right)^s\max_\epsilon
       \sum_{d\equiv\epsilon\ (2)}r_d(\beta).
\]
For torsion degree-two factors as in Proposition~\ref{torsion},
one may use two in place of $q/(q-1)$ for those factors.
For the relative fundamental class of a compact $K$-oriented
manifold, the numbers $r_d(\beta)$ are the ranks of
multiplication by $U$ on $H^d(M;K)$.
\end{corollary}
\begin{proof}
Use the cap estimates, Theorem~\ref{intro-rank} and the
associativity of cap and cup with Poincar\'e--Lefschetz duality.
\end{proof}

For example, on a closed connected manifold, if $U\ne0$ and the
remaining dimension is positive and even, its two endpoint
ranks are one. If the pairing between two remaining
positive even degrees has rank $\rho>0$, then
$\vol M{(\F_q)}\ge(q/(q-1))^s(\rho+2)$.
For $q=2$ the $2^s$ cap chains use disjoint sets of input terms.
Even if their back faces coincide, each chain is an even-dimensional
cycle of even support size. Thus one may round $\rho+2$ up to an
even integer before multiplying by $2^s$.

\subsection{Products of the rank estimates}
For closed manifolds $M,N$ oriented over $K=\F_q$, take
products $U,V$ of classes of positive even degree on the two factors, with
$s,t$ factors respectively. Put
\[
   A_\epsilon=\sum_{d\equiv\epsilon\ (2)}\rk(U\smile-),
   \qquad C_\epsilon=\sum_{d\equiv\epsilon\ (2)}\rk(V\smile-).
\]
Here each multiplication rank is taken in degree $d$ on its
own manifold. By the K\"unneth formula the parity sums for
multiplication by $U\times V$ on $M\times N$ are
$A_0 C_0+A_1 C_1$ and $A_0 C_1+A_1 C_0$. Thus the bound
of Corollary~\ref{mult} for this product is at least the
product of the two bounds for $U$ and $V$ individually.
The same is true with the improved translation factor for
torsion classes.

This also gives a multiplicative inequality for the suprema
of the cohomological bounds as the cup factors vary, including
the empty product. The statement concerns the lower bounds;
it makes no upper-bound claim on the volume of a product.

\section{Projective spaces and bundles}

\subsection{Complex projective spaces}
\begin{proposition}
For $n\ge1$, $\vol{\CP^n}{(\F_2)}=2^n$.
\end{proposition}
\begin{proof}
The generator $h\in H^2(\CP^n;\F_2)$ has $h^n\ne0$, so
Corollary~\ref{cap} gives the lower bound, also a consequence of \cite[Lemma~3]{Blanchi}. For the upper bound
consider
\[
  \RP^{2n}\longrightarrow\RP^{2n+1}
                   \longrightarrow\CP^n.
\]
The second map takes a real line in $\mathbb C^{n+1}$ to its
complex span. The pullback of the tautological complex line is
the complexification of the tautological real line. The first
Chern class reduces modulo two to $x^2$, where $x$ is the
degree-one generator on $\RP^{2n}$. Thus the composite pulls
$h^n$ back to $x^{2n}\ne0$ and has mod-two degree one.

The value $\vol{\RP^{2n}}{(\F_2)}=2^n$ follows from the
calculation in \cite{Blanchi}. Here is the cycle giving the upper
bound. Realise $S^{2n}$ as the join of $S^0$ and $n$ circles, each
divided into two semicircles oriented around the circle. Joining
one vertex of $S^0$ with one arc in each circle yields $2^{n+1}$
singular simplices. Order them by join factors and the
orientations of the arcs. Their sum over $\F_2$ is a fundamental
cycle: top open cells are covered once, and every facet is
paired with an identically parametrised facet. The antipodal
action exchanges the top simplices in pairs and respects the
parametrisations. Project one representative per pair to
$\RP^{2n}$. The transfer sends this chain to the sphere cycle.
As transfer is injective on singular chains, the projected chain
is a cycle. It represents the mod-two fundamental class since
its transfer is fundamental. Pushing forward along the displayed
map proves $\vol{\CP^n}{(\F_2)}\le2^n$.
\end{proof}
The source of the last map is nonorientable for $n>0$, so this
construction does not compute the integral volume of $\CP^n$.
More generally, on any closed orientable $2n$-manifold whose mod-two
cohomology ring is generated in degree two, some product of $n$
degree-two classes is nonzero. Its integral volume is therefore
at least $2^n$.

One can also compare the two series of projective spaces in all
coefficient rings. Sending a complex line in $\mathbb H^{n+1}$
to its quaternionic span defines a map $\CP^{2n+1}\to\HP^n$.
Its restriction to a hyperplane $\CP^{2n}$ has degree $\pm1$,
since the degree-four generator pulls back, up to sign, to $h^2$.
This follows from the splitting of the underlying complex bundle
of the pulled-back quaternionic line as the tautological line and
its conjugate. Consequently
\[
 2^n\le\vol{\HP^n}{(\F_2)}\le\vol{\CP^{2n}}{(\F_2)}=4^n ,
\]
where the lower bound is Corollary~\ref{cap}. The comparison
$\vol{\HP^n}R\le\vol{\CP^{2n}}R$ is valid for any seminormed
coefficient ring.

\subsection{Projective bundles}

Let $B$ be a closed connected manifold and $\pi:P(E)\to B$ the projectivisation of a complex or
quaternionic vector bundle of rank $k\ge1$. Write $u$ for the
integral class given by the top Chern class of the tautological
line (of complex rank two in the quaternionic case), with sign
chosen so its restriction to the fibre is the standard generator.
Its degree is two or four. Since $u^{k-1}$ integrates to one on
the fibre,
\begin{equation}\label{fiber}
 \pi_*(u^{k-1}\frown[P(E)]_R)=[B]_R.
\end{equation}
This holds over $\F_2$ without orientability assumptions and
over the other rings when $B$ is oriented, using the canonical
fibre orientation. It follows from the projection formula for
integration along the fibre, or from the Thom isomorphism.
The projective bundle theorem gives the graded module
decomposition
\begin{equation}\label{LH}
 H^*(P(E);R)=\bigoplus_{j=0}^{k-1}u^j\pi^*H^{*-j\deg u}(B;R).
\end{equation}

\begin{proposition}
For $0\le i<k$,
\[
 \vol{P(E)}{(\F_2)}\ge
 \max\{2^{k-1}\vol B{(\F_2)},\;2^i(k-i)B_{\F_2}(B)\}.
\]
If $B$ is oriented, the estimate holds with $\F_q$ in place of $\F_2$ throughout and with $q/(q-1)$ in place of $2$ in the two exponential factors.
\end{proposition}
\begin{proof}
Cap with $u^{k-1}$, apply Corollary~\ref{cap} and push to $B$ using \eqref{fiber}. For the second estimate, multiplication by $u^i$ is injective on the first $k-i$ summands of \eqref{LH}. All shifts are even, so Corollary~\ref{mult} counts $k-i$ copies of the larger parity sum.
\end{proof}
For instance, on a product with $\CP^{k-1}$ this gives a factor $2^{k-1}$ over the mod-two support of the base. The argument does not require the bundle to be trivial.

\section{Measured coefficients}\label{measured}

Let $(X,A)$ be a connected finite CW pair with fundamental group
$\Gamma$, and let $\widetilde X$ denote its universal cover.
For a probability-measure-preserving action of $\Gamma$ on a
standard probability space $(\Omega,\mu)$, consider the complex
\[
  L^\infty(\Omega;\Z)\otimes_{\Z\Gamma}
              C_*(\widetilde X,\widetilde A;\Z).
\]
We use the right action on functions induced by the left action
on $\Omega$. Express a chain as $c=\sum_j f_j\otimes\sigma_j$,
using distinct orbits of singular simplices not in the lifted
subspace. Its integral mass and its support mass are respectively
$\sum_j\int_\Omega|f_j|\,d\mu$ and
$\sum_j\mu(\{f_j\ne0\})$. The support mass is no larger than
the integral mass. For an integral homology class, take the
infimum over representatives of its image under the inclusion of
the constant functions. Write $\vol\alpha\Omega$ for the
integral mass seminorm. For the relative fundamental class, the
infimum of $\vol{M,\partial M}\Omega$ over standard actions is
the integral foliated simplicial volume, written
$\vol{M,\partial M}{\mathrm{IF}}$ (see \cite{LMR,Cost}).
The argument below works for manifolds whose pair has finite CW
homotopy type.

\begin{theorem}\label{foliated}
For a compact connected oriented manifold $M$ of finite CW pair
type, every standard probability-measure-preserving action of
$\pi_1(M)$ satisfies
\[
 \vol{M,\partial M}\Omega\ge
 \max_{\epsilon\in\{0,1\}}
               \sum_{d\equiv\epsilon\ (2)}b_d^{(2)}(M).
\]
The same bound holds for the infimum of the support masses and
hence for integral foliated simplicial volume. In particular,
\[
      \vol{M,\partial M}{\mathrm{IF}}\ge |\chi(M)|.
\]
\end{theorem}
\begin{proof}
Write $\mathcal N\Gamma$ for the group von Neumann algebra and
$\mathcal D=L^\infty(\Omega;\mathbb C)\bar\rtimes\Gamma$
for the crossed product, with its probability trace.
Use the inclusions of the group algebra and the function algebra
in $\mathcal D$ so that $f\cdot g=g^{-1}fg$. Regard $\mathcal D$
as a right $\mathbb Z\Gamma$-module by multiplication and as a
left $\mathcal D$-module by multiplication. In cohomology use
the left $\Gamma$-action $g:a\mapsto ag^{-1}$ on that module.
Thus a cochain $a$ on the universal cover satisfies
$a(g\tau)=a(\tau)g^{-1}$.

The cap construction below uses the crossed-product coefficient
pairing as in the von Neumann rank argument of \cite[Theorem~3.10]{BS}.
For a parametrised cycle $c$ representing the integral
fundamental class, define
\[
       E_d(a)_j=a(\sigma_j[0,\ldots,d]) f_j
\]
on cocycles. Its values are in the left ideals $\mathcal Df_j$.
For a fixed parity take the sum $W_e$ of the images of these
maps in degrees $d\le e$. Map a word $w$ to the class of
$\sum_j w_j\otimes\sigma_j[e,\ldots,m]$. The usual cap formula
with local coefficients is well-defined here: the two expressions $f\otimes g\sigma$ and $(g^{-1}fg)\otimes\sigma$ give the same answer because
$a(g\tau)f\,g=a(\tau)g^{-1}fg$.
The coefficient pairing $(a,f)\mapsto af$ is equivariant
with the indicated actions. Capping with $c$ therefore agrees
in homology with capping with the integral fundamental class
by naturality for the inclusion of constants. In particular,
it gives Poincar\'e--Lefschetz duality with the local system
$\mathcal D$.

For $d<e$ of the same parity the back-face chain for $E_d(a)$
is the cap chain of $a\smile 1_{e-d}$, exactly as in
Lemma~\ref{eval}; it is a boundary. Thus
$W_e/W_{e-2}$ maps onto $H_{m-e}(M,\partial M;\mathcal D)$,
whose von Neumann dimension equals that of
$H^e(M;\mathcal D)$ by duality. Additivity and monotonicity of
extended von Neumann dimension now give
\[
 \sum_{e\equiv\epsilon\ (2)}\dim_{\mathcal D} H^e(M;\mathcal D)
      \le \sum_j\dim_{\mathcal D}(\mathcal D f_j)
      =\sum_j\mu(\{f_j\ne0\}).
\]
Indeed $f_j$ is integer-valued and bounded, so its support
projection generates the same left ideal, whose dimension
is its trace. Extension of scalars along the trace-preserving inclusion
$\mathcal N\Gamma\subset\mathcal D$ is flat and preserves extended
dimension \cite[Theorems~2.6 and~4.3]{Sauer}. Applied to the finite
cellular cochain complex it therefore commutes with cohomology and
identifies the dimensions on the left with the $L^2$-Betti numbers of $M$. The Euler characteristic assertion follows
from the $L^2$-Euler characteristic formula.
\end{proof}

The proof in fact gives the same estimate with the dimension of
the cap image for any integral relative homology class on a finite
CW pair, in place of the Betti number. The two parity estimates also bound the total von Neumann rank
of an integral homology class by twice its parametrised support
seminorm, independently of its degree. For positive degrees compare
the degree-dependent estimate of Braun and Sauer \cite[Theorem~3.10]{BS}
for continuous integer-valued coefficients on a Cantor space.
The result for fundamental classes requires no residual finiteness
of the fundamental group.
The earlier individual-degree $L^2$-Betti estimates for integral
foliated simplicial volume imply a bound with a dimension-dependent
factor for the Euler characteristic \cite[Proposition~6.13]{LMR}.
The above argument removes that factor. Even-dimensional spheres
show that the constant cannot be improved.


\begin{thebibliography}{99}

\bibitem{Blanchi} L. Blanchi,
  Integral and $p$-adic simplicial volumes of real projective spaces and lens spaces,
  preprint, 2026, \href{https://hexagonmath.org/2612.03086v1}{Hexagon 2612.03086v1}.

\bibitem{BS} S. Braun and R. Sauer,
  Volume and macroscopic scalar curvature,
  \emph{Geom. Funct. Anal.} \textbf{31} (2021), 1321--1376.

\bibitem{KL} S. Kionke and C. L\"oh,
  A note on $p$-adic simplicial volumes,
  \emph{Glasg. Math. J.} \textbf{63} (2021), 563--583.
  \href{https://doi.org/10.1017/S0017089520000385}{doi:10.1017/S0017089520000385}.

\bibitem{Cost} C. L\"oh,
  Cost vs. integral foliated simplicial volume,
  \emph{Groups Geom. Dyn.} \textbf{14} (2020), 899--916.
  \href{https://arxiv.org/abs/1809.09660}{arXiv:1809.09660}.

\bibitem{LohFp} C. L\"oh,
  Simplicial volume with $\mathbb F_p$-coefficients,
  \emph{Period. Math. Hungar.} \textbf{80} (2020), 38--58.

\bibitem{LMR} C. L\"oh, M. Moraschini and G. Raptis,
  On the simplicial volume and the Euler characteristic of (aspherical) manifolds,
  \emph{Res. Math. Sci.} \textbf{9} (2022), article 44.
  \href{https://doi.org/10.1007/s40687-022-00341-3}{doi:10.1007/s40687-022-00341-3}.

\bibitem{Sauer} R. Sauer,
  \href{https://arxiv.org/abs/math/0312411}{$L^2$-Betti numbers of discrete measured groupoids}, arXiv:math/0312411.
\end{thebibliography}
\end{document}